\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{hypothesis}{Hypothesis}

\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem*{thmC}{Theorem C}
\newtheorem*{corD}{Corollary D}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\MT}{\mathsf{MT}}

\newcommand{\gr}{\operatorname{gr}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\CS}{\operatorname{CS}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\comp}{\operatorname{comp}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\B}{\mathrm{B}}
\newcommand{\trdeg}{\operatorname{trdeg}}

\newcommand{\per}{\operatorname{per}}

\begin{document}

\hypersetup{pdftitle={Chern-Simons invariants of hyperbolic 3-manifolds are rational or transcendental},pdfauthor={Shawn Krisman}}
\title[Chern--Simons invariants are rational or transcendental]{Chern--Simons invariants of hyperbolic 3-manifolds
are rational or transcendental}

\author{Shawn Krisman}


\begin{abstract}
Assume two results announced by OpenAI in December 2026, the period orbit bound (a Galois-theoretic lower bound for
the transcendence degree of periods) and the \'etale realization lemma for mixed Tate motives over number fields,
together with that release's presentation of path motives as compatibly presented systems, extended to number-field
points. Let $M$ be a complete oriented hyperbolic $3$-manifold of finite volume, with invariant trace field $k$.
Under these assumptions we prove that either $\CS(M)\in\QQ\pi^2$, or $\pi$, the volume and the Chern--Simons
invariant of $M$ are algebraically independent; so $\CS(M)/\pi^2$ is rational or transcendental. The second case
holds whenever $k\cap\overline{k}\subset\RR$, for instance when $[k:\QQ]$ is odd, as for the Weeks manifold. Neumann
and Yang showed that Ramakrishnan's conjecture would make $\CS(M)/\pi^2$ irrational under exactly this condition, and
no case had been proved. The main new ingredient is an explicit computation of the complex period of the rank two
mixed Tate motive attached to the Bloch invariant of $M$, framed by the motivic Rogers dilogarithm. A Betti framing
of a natural two-parameter shape kills the weight-two coaction exactly when its parameters form a rational
flattening, and the resulting period is $-\CS(M)+i\vol(M)$ modulo $\QQ\pi^2$. We then bound from below the $2$-adic
Galois image of the motive together with its complex conjugate. When the class of the motive is anti-invariant
under complex conjugation, as for every amphicheiral manifold, the period computation alone gives
$\CS(M)\in\QQ\pi^2$. The same method gives a self-contained proof that $\pi$ and $\vol(M)$ are algebraically
independent for every $M$; this part also follows from a concurrent claim of Goel (Hexagon 2612.01575) combined with the classical
description of the volume as a mixed Tate period.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Results}
Let $M$ be an oriented complete hyperbolic $3$-manifold of finite volume, closed or cusped. Its volume $\vol(M)$
and its Chern--Simons invariant $\CS(M)\in\RR/\pi^2\ZZ$ are the two basic real invariants of the hyperbolic
structure. Neumann and Yang \cite{NY99} showed that both are values of the Bloch regulator on the Bloch invariant
$\beta(M)\in\mathcal B(k)\otimes\QQ$, where $k=k(M)\subset\CC$ is the invariant trace field. Only rationality
results are known about $\CS(M)$: $\CS(M)\in\frac{\pi^2}2\ZZ$ if $M$ is amphicheiral, and Neumann and Yang
\cite[after Thm.~1.3]{NY99} show that $\CS(M)\in\QQ\pi^2$ whenever $k$ is a quadratic extension of a totally real
field. Following them, we call $\CS(M)$ \emph{rational} if it lies in $\QQ\pi^2$. They also observed
\cite[after Thm.~1.3]{NY99}, \cite{NY95} that Ramakrishnan's conjecture would make $\CS(M)$ irrational whenever
$k\cap\overline k\subset\RR$. No case of irrationality has been proved unconditionally. For volumes, Gabai, Meyerhoff and Milley list irrationality as an open
problem \cite[Problem~10.32]{GMM09}, and Thurston asked to show that the volumes are not all rationally related
\cite[Problem~23]{Thu82}.

In December 2026 OpenAI announced a family of results on periods, among them the \emph{period orbit bound}
\cite[Thm.~7.3]{OAI-Mono} and an \emph{\'etale realization lemma} \cite[Lemma~3.1]{OAI-Zeta}. We state them as
Hypotheses~\ref{hyp:A} and~\ref{hyp:B} in Section~\ref{sec:hyp}, with their exact source lines. Both are
unrefereed. Our results are conditional on these two statements and on one further input from that release, the
presentation of path motives of $\mathbb P^1\setminus\{0,1,\infty\}$ as compatibly presented systems
\cite[\S3]{OAI-Zeta}, which is stated there for rational endpoints and which we use at number-field points
(Hypothesis~\ref{hyp:C}). We refer to Hypotheses~\ref{hyp:A}--\ref{hyp:C} as \emph{the hypotheses}.

\begin{thmA}
Assume the hypotheses. Let $M$ be an oriented complete hyperbolic $3$-manifold of finite volume, with invariant trace
field $k\subset\CC$. Then exactly one of the following holds:
\begin{enumerate}
\item[(a)] $\CS(M)\in\QQ\pi^2$;
\item[(b)] $\pi$, $\vol(M)$ and any real number representing $\CS(M)$ are algebraically independent over $\QQ$.
\end{enumerate}
In particular $\CS(M)/\pi^2$ is either rational or transcendental. Alternative~(b) holds whenever
$k\cap\overline k\subset\RR$, for example when $[k:\QQ]$ is odd.
\end{thmA}

The Weeks manifold has a cubic invariant trace field \cite[Ex.~9.3]{NY99}, so alternative~(b) holds for it: its
Chern--Simons invariant $\CS/2\pi^2\equiv0.0600430666787\ldots$ is transcendental over $\QQ(\pi,\vol)$.
Theorem~\ref{thm:several} gives a version for several manifolds at once: the transcendence degree of the field
generated by $\pi$ and the volumes and Chern--Simons invariants of $M_1,\dots,M_n$ is at least one more than the
rank of a span of extension classes.

Which alternative holds is decided by the motive $X_\beta$ attached to $\beta=\beta(M)$ below. Let $\tau$ induce
complex conjugation on a Galois closure of $k$. Under the hypotheses, alternative~(a) holds exactly when $\tau^*e(\beta)=-e(\beta)$
for the class $e(\beta)$ of $X_\beta$; in that case Theorem~B below gives $\CS(M)\in\QQ\pi^2$ without any
hypothesis. This happens for every amphicheiral $M$. It also happens, chiral or not, when $k$ is stable under complex
conjugation with totally real fixed field $k^+$ (for instance $k$ imaginary quadratic). Then
$\Gal(L/k^+)$ is generated by $\Gal(L/k)$ and $\tau$, and fixes $e(\beta)+\tau^*e(\beta)$. So this class comes from
$\Ext^1_{\MT(k^+)}(\QQ(-2),\QQ(0))$, which vanishes because $K_3(k^+)\otimes\QQ=0$ \cite{Bor77}. This is consistent
with the rationality theorem of Neumann and Yang, which covers every $k$ that is quadratic over a totally real
field. The condition
$k\cap\overline k\subset\RR$ rules it out by a Galois descent argument. The figure-eight knot complement is the
control: $\CS=0$, and the proof lands in alternative~(a) at a named step (Section~\ref{sec:controls}).

The input that makes Theorem~A possible is a motivic description of the Chern--Simons invariant. For a Bloch
element $\beta$ over a number field $L$ we construct a rank two mixed Tate motive $X_\beta$, an extension of
$\QQ(-2)$ by $\QQ(0)$, and compute its period $P$ (Section~\ref{sec:bloch}).

\begin{thmB}
Let $\beta=\sum_jn_j[z_j]$ satisfy the Bloch condition over a number field $L\subset\CC$. Fix compatible
determinations of $\log z_j$, $\log(1-z_j)$ and $\Li_2(z_j)$, and let $a_j,b_j\in\QQ$ be a rational flattening, that
is, $\sum_jn_j(\log z_j+2\pi ia_j)\wedge(\log(1-z_j)+2\pi ib_j)=0$ in $\bigwedge^2_\QQ\CC$ (see \eqref{eq:flat}).
Then
\begin{align*}
P&\equiv\textstyle\sum_jn_jR_j\pmod{\QQ\pi^2},\qquad\text{where}\\
R_j&=\Li_2(z_j)+\tfrac12\log z_j\log(1-z_j)\\
&\qquad+\pi i\bigl(a_j\log(1-z_j)-b_j\log z_j\bigr),
\end{align*}
and $\operatorname{Im}P=\sum_jn_jD(z_j)$ exactly. For $\beta=\beta(M)$,
\[
P\equiv-\CS(M)+i\vol(M)\pmod{\QQ\pi^2}.
\]
\end{thmB}

This is Theorem~\ref{thm:period} with Proposition~\ref{prop:volcs}. The right side of the first formula is
Neumann's flattened Rogers dilogarithm \cite{Neu04}, with rational instead of integral flattenings. The point is that
the flattening is forced by the motive: a Betti framing of the Rogers-framed motive, of the shape fixed in
Appendix~\ref{app:period} and parametrised by rationals $(a_j,b_j)$, kills its weight-two coaction exactly when
$(a_j,b_j)$ is a rational flattening (Proposition~\ref{prop:flat}). Two published routes to the identification
of $\operatorname{Re}P$ with $-\CS(M)$ are incomplete. The equality of the Beilinson and Cheeger--Chern--Simons
classes on $K_3(\CC)$ is proved in \cite{DHZ00} only modulo $\RR(2)$ (Theorem~3 there); the full statement is their
Conjecture~4. Goncharov \cite[\S1.6]{Gon99} defers his proof. We avoid both by computing the period directly. We
checked Theorem~B numerically at the Weeks manifold against the value of $\CS$ that Neumann and Yang obtain from the
$\eta$-invariant (Section~\ref{sec:controls}).

The same method, without the hypothesis on $k$, gives the following.

\begin{thmC}
Assume the hypotheses. For every complete hyperbolic $3$-manifold $M$ of finite volume, the
numbers $\pi$ and $\vol(M)$ are algebraically independent over $\QQ$. In particular $\vol(M)$ is transcendental.
\end{thmC}

\begin{corD}
Assume the hypotheses. Then $\pi$ and Catalan's constant $G$ are algebraically independent,
and so are $\pi$ and $L(2,\chi_{-3})=\sum_{n\ge1}\left(\frac{n}{3}\right)n^{-2}$.
\end{corD}

Indeed the Whitehead link complement has volume $4G$ \cite[\S1.7]{MR03}. The figure-eight knot complement has
volume $2D(e^{i\pi/3})=\tfrac{3\sqrt3}{2}L(2,\chi_{-3})$. Corollary~D is the case $k=\QQ(i)$, resp.\
$k=\QQ(\sqrt{-3})$, of Theorem~C. We do not claim Theorem~C and Corollary~D as new: they also follow from a
concurrent general claim of Goel, combined with the volume part of Theorem~B (see Section~\ref{subsec:other}). We
include them because our proof is short and self-contained given the hypotheses.

\subsection{Method}
For $\beta=\sum_j n_j[z_j]$ in the Bloch group of a number field $L$ we build an extension $X_\beta$ of $\QQ(-2)$ by
$\QQ(0)$ in the category $\MT(L)$ of mixed Tate motives. It is the minimal subquotient, framed by the motivic Rogers
dilogarithm, of a sum of dilogarithm motives and products of Kummer motives. Three facts about $X_\beta$ are needed.
\begin{enumerate}
\item The Bloch condition $\sum_j n_j\, z_j\wedge(1-z_j)=0$ makes $X_\beta$ zero or of rank two
(Proposition~\ref{prop:rank2}). We prove this in Appendices~\ref{app:coaction} and~\ref{app:period} through the
$(1,1)$ part of the coaction on motivic periods. The only input is the period matrix of the dilogarithm motive.
\item Its period is given by Theorem~B.
\item The $2$-adic Galois image of $X_\beta\oplus X_{\tau\beta}$, with $\tau$ inducing complex conjugation, has a
unipotent part containing a vector group of dimension equal to the rank of $\{e(\beta),e(\tau\beta)\}$
(Proposition~\ref{prop:galois}). This
rests on the injectivity of $2$-adic realization on $\Ext^1$, which is where Hypothesis~\ref{hyp:B} enters.
\end{enumerate}
The orbit bound then moves the period matrix by this group. Translations along a non-diagonal vector change
$\operatorname{Im}P$ freely, and the torus changes $\pi^2$, which gives Theorem~C. The diagonal case would force
$\vol(M)=0$. When the rank is two, $\operatorname{Re}P$ moves as well, which gives alternative~(b) of Theorem~A.
When the rank is one, $\tau^*e(\beta)=-e(\beta)$, and Theorem~B gives alternative~(a). The rank is two when
$k\cap\overline k$ is real, by a Galois descent argument.

\subsection{Relation to other work}\label{subsec:other}
\emph{Concurrent work.} While this paper was being written, three related claims appeared, none of them refereed.
\begin{itemize}
\item Goel \cite{Goe26} claims Grothendieck's period conjecture for all mixed Tate motives over number fields. He
uses Hypotheses~\ref{hyp:A} and~\ref{hyp:B}, the path-motive presentation results of \cite[\S3]{OAI-Zeta}, and the
motivic universality results of Kupers, Rudenko and Sierra \cite{KRS26a,KRS26b} (with work of
Charlton--Matveiakin--Radchenko--Rudenko and of Goncharov). His Corollary on extension periods (\texttt{cor:ext-indep}) says that periods of
$\QQ$-independent classes in $\Ext^1(\QQ(0),\QQ(n))$ are algebraically independent over $\overline\QQ(\pi)$. He
names hyperbolic volumes and Catalan's constant as planned applications, and does not mention the Chern--Simons
invariant. Applied to a basis of the span of $e(\beta(M))$ and $e(\tau\beta(M))$, his Corollary, together with the classical
description of $\vol(M)$ as the imaginary part of the period (the volume part of Theorem~B) and
Theorem~\ref{thm:period}(iii), gives Theorem~C and Corollary~D; we credit those to him as well. It would give
Theorem~A, once one also has the identification $\operatorname{Re}P\equiv-\CS(M)$ of Theorem~B, the relation
$P_\sigma(\tau\beta)\equiv\overline{P_\sigma(\beta)}$, the rationality in the anti-invariant case, and the
independence of $e(\beta)$ and $e(\tau\beta)$ when $k\cap\overline k\subset\RR$ (proof of Theorem~A). Our argument
needs only the hypotheses of Section~\ref{sec:hyp}, applied to one explicit rank-three system (the push-out of
$X_\beta\oplus X_{\tau\beta}$), and not \cite{KRS26a,KRS26b}.
\item A Lean development \cite{Kar26}, built on the Lean sources of the OpenAI release, claims $G\notin\overline\QQ$.
It uses a path-integral expression for $G$ and the formalised transfer theorem of that release. Corollary~D adds
the algebraic independence from $\pi$.
\item Ryan \cite{Rya26} claims period injectivity, under Hypothesis~\ref{hyp:A}, for the motivic fundamental
groupoid of $\Gm\setminus\mu_N$. He notes that the case $N=4$ should give the independence of $\pi$ and $G$, but
does not write it out.
\end{itemize}
To our knowledge no other source states Theorem~A, the transcendence of $\CS(M)/\pi^2$ for any hyperbolic $M$, its
irrationality under any hypothesis other than Ramakrishnan's conjecture \cite{NY95,NY99}, or the identification of the Chern--Simons invariant with the real part of a mixed Tate period in
the form of Theorem~B, conditionally or otherwise. Our claim to novelty is restricted to these.

\emph{Lewko} \cite{Lew26} used Hypotheses~\ref{hyp:A} and~\ref{hyp:B} on 12~December 2026 to settle the rational simplex problem of
Cheeger and Simons: a spherical tetrahedron with dihedral angles in $\pi\QQ$ fills a rational or transcendental
fraction of $S^3$. His argument applies the orbit bound only to \emph{homogeneous linear} relations inside one
column of the period matrix of a quadric relative to its coordinate walls. That yields the dichotomy ``rational or
transcendental''. It does not exclude an algebraic value, it gives no independence from $\pi$, and it does not
concern hyperbolic manifolds or Chern--Simons invariants. Here the relation $F(\pi,\vol,\CS)=0$ is arbitrary and
non-linear; the torus part of the Galois image moves $\pi^2$, while the unipotent part moves $\vol$ and $\CS$. Lewko's
Lemma~7.3 is our Lemma~\ref{lem:injective}.

OpenAI's earlier note on Catalan's constant \cite[concluding section]{OAI-Cat} deduces from $G\notin\QQ$ that every
arithmetic hyperbolic $3$-orbifold over $\QQ(i)$ has irrational volume. The Lean scope note of the December release
\cite{OAI-Lean} lists no result on $L(2,\chi)$, Catalan's constant, hyperbolic volumes or Chern--Simons invariants.
Goncharov \cite{Gon99} constructed mixed Tate motives whose real periods are hyperbolic volumes. Our motive $X_\beta$
is the rank two piece of the same kind of object, and the new point is its full complex period.

\subsection{What is proved, and what is assumed}
Theorems~A and~C and Corollary~D are proved conditionally on Hypotheses~\ref{hyp:A}--\ref{hyp:C}, as stated in
Section~\ref{sec:hyp}. Theorem~B is unconditional, apart from the presentation of the dilogarithm motive discussed in
Section~\ref{sec:hyp}, which is only needed to apply Hypothesis~\ref{hyp:A}. The hypotheses come from AI-generated
preprints that have not been refereed. The Lean scope note \cite{OAI-Lean} excludes the period orbit bound from the
formal statements. The orbit bound has the strength of Grothendieck's period conjecture for motives whose $2$-adic
image is known. Its consequences include several statements that are classically open and are now claimed by the
same release (unrefereed). One is the algebraic independence of $\pi$ and $e$, claimed outright in \cite{OAI-Sch}.
Theorem~A and Corollary~D are statements of the same kind: classically open, and here deduced from the hypotheses.

Everything else is classical, and we cite it:
\begin{itemize}
\item the Bloch invariant and the volume and Chern--Simons formulas of Neumann and Yang \cite{NY99,Neu04};
\item the Tannakian description of $\MT(L)$ \cite{DG05};
\item the dilogarithm motive and its period matrix \cite{BD94,HW98}, \cite[\S\S2, 7, 11]{Hai94};
\item Borel's theorem \cite{Bor77};
\item Merkurjev--Suslin \cite{MS90} and Quillen's finite generation \cite{Qui73}.
\end{itemize}

\subsection*{Organisation}
Section~\ref{sec:hyp} states the hypotheses. Section~\ref{sec:bloch} constructs $X_\beta$ and states its period.
Section~\ref{sec:galois} computes the Galois image. Section~\ref{sec:proofs} proves the theorems, and
Section~\ref{sec:controls} discusses examples and the cases where the argument must fail. The appendices prove the
coaction lemma (Appendix~\ref{app:coaction}) and the period theorem (Appendix~\ref{app:period}).

\section{The hypotheses}\label{sec:hyp}

We quote the statements we use. Line numbers refer to the \LaTeX{} sources of the December 11, 2026 editions in
the repository \texttt{openai/math}.

\begin{hypothesis}[Period orbit bound; {\cite[Thm.~7.3, \texttt{main.tex} lines 3210--3223]{OAI-Mono}}]\label{hyp:A}
Let $U$ be a compatibly presented system at a number field point, with Betti to de Rham comparison $c_U$. In the
Betti marking the identity component of the Zariski closure of the dyadic Galois image is defined over $\QQ$; write
$G$ for this rational group. Every polynomial over $\Qbar$ vanishing at $c_U^{-1}$ vanishes on $G(\CC)c_U^{-1}$. In
particular $\trdeg_{\Qbar}\Qbar(c_U)\ge\dim G$, where $\Qbar(c_U)$ is generated by the matrix entries in rational
Betti and algebraic de Rham bases.
\end{hypothesis}

A \emph{compatibly presented system} (loc.\ cit., \S8.1, lines 3376--3392) is a subquotient of a finite sum of
tensor products of Tate objects and of cohomology of smooth quasi-projective varieties, possibly relative to a
smooth divisor. It carries Betti (mixed Hodge), algebraic de Rham and $2$-adic realizations, and the defining
subobjects correspond under comparison.

\begin{hypothesis}[\'Etale realization; {\cite[Lemma~3.1, \texttt{main.tex} lines 579--594]{OAI-Zeta}}]\label{hyp:B}
For a number field $F_0$ and a prime $p$, $p$-adic \'etale realization is an exact tensor functor from rational
mixed Tate motives over $F_0$ to continuous Galois representations, whose underlying fibre functor is the Betti
functor tensored with $\QQ_p$, and which agrees with \'etale and singular cochains on finite diagrams of smooth
schemes. If an extension of $\QQ(0)$ by $\QQ(n)$, $n\ge1$, comes from $c\in H^1_{\rm mot}(F_0,\ZZ(n))$, its realized
class lifts to $H^1(F_0,\ZZ_p(n))$ with reduction modulo $p^a$ equal to the \'etale image of $c\bmod p^a$ for every
$a$.
\end{hypothesis}

The proof of Hypothesis~\ref{hyp:B} in \cite[App.~A]{OAI-Zeta} uses only earlier literature. Hypothesis~\ref{hyp:A}
rests on the new methods of the release. We use Hypotheses~\ref{hyp:A} and~\ref{hyp:B} for the same kind of object as the odd zeta paper
\cite{OAI-Zeta}: mixed Tate subquotients of path motives of $\mathbb P^1\setminus\{0,1,\infty\}$ at a number field
point. That paper presents such path motives as compatibly presented systems (\cite[\S3]{OAI-Zeta}, ``Ordinary and
tangential endpoints'', Prop.~``path-pair'' and the suspension lemma). Its statements are made for endpoints in
$Y(\QQ)$. Its proofs (\cite[Prop.~3.2, Lemma~3.3, \S3.1]{OAI-Zeta}) use only that the endpoints, the tangent vectors
and the ratios $du(y)/u(x)$ are defined over the base number field: Beilinson's construction \cite[Prop.~3.4]{DG05}
holds over any field, and the suspension variety of \cite[Lemma~3.3]{OAI-Zeta} is defined over the field of
definition of the divisor. We take this extension for granted and state it as a hypothesis; it is the first step of the paper that is not
checked line by line.

\begin{hypothesis}[Path motives at number-field points; extending {\cite[Prop.~3.2, Lemma~3.3, \S3.1]{OAI-Zeta}}]\label{hyp:C}
For every number field $L\subset\CC$ and every $z\in L\setminus\{0,1\}$, the path motive of
$\mathbb P^1\setminus\{0,1,\infty\}$ from $\vec1_0$ to $z$, truncated at length two, is a compatibly presented system
over $L$.
\end{hypothesis}

 The dilogarithm motive
$P(z)$ below is its subquotient whose periods are the iterated integrals $1$, $\int_0^z\omega_1$ and
$\int_0^z\omega_1\omega_0$, with $\omega_0=dx/x$, $\omega_1=dx/(1-x)$ \cite{BD94,DG05}. The Kummer motive
$K(a)=H^1(\Gm,\{1,a\})$ is cohomology relative to a smooth divisor of dimension zero, so it needs no suspension.
Hypothesis~\ref{hyp:A} allows any number field point. Our only additional operation is a motivic
subquotient, which the definition allows: its realizations correspond because realization is an exact functor on
$\MT(L)$ (\cite[\S\S2.14--2.15]{DG05} and Hypothesis~\ref{hyp:B}).

\section{The Bloch motive and its period}\label{sec:bloch}

\subsection{Conventions}
Let $L\subset\CC$ be a number field and $\sigma$ the inclusion. We use the Tannakian description of $\MT(L)$
\cite{DG05}:
\begin{itemize}
\item we write $\omega_\dR$ for the canonical $\QQ$-valued fibre functor $\omega=\bigoplus_n\Hom(\QQ(-n),\gr^W_{2n})$
of \cite[\S2.1]{DG05}. By \cite[Prop.~2.10]{DG05} the algebraic de Rham realization is $\omega_\dR\otimes_\QQ L$, so
bases of $\omega_\dR(M)$ are algebraic de Rham bases. In particular $M_\dR=\bigoplus_w\gr^W_{2w}M_\dR$ canonically;
\item $G^\dR=\operatorname{Aut}^\otimes(\omega_\dR)=\Gm\ltimes U$ with $U$ pro-unipotent, and
$\Ext^1_{\MT(L)}(\QQ(0),\QQ(n))=\Hom_{\Gm}(U^{\rm ab},\Ga(n))$, which is $L^\times\otimes\QQ$ for $n=1$ and
$K_3^{\rm ind}(L)\otimes\QQ$ for $n=2$ \cite[\S\S1.6, 2.1]{DG05}.
\end{itemize}
We write $t=2\pi i$. The Betti realization $M_\B$ is taken at $\sigma$, and $\comp:M_\dR\otimes\CC\to M_\B\otimes\CC$
is the comparison isomorphism. Objects are normalised cohomologically: $\QQ(-n)$ has weight $2n$, de Rham generator
$f_n$ and rational Betti generator $g_n$ with $\comp(f_n)=t^ng_n$.

Let $E$ be an extension of $\QQ(-2)$ by $\QQ(0)$ with de Rham basis $(e_0,\omega)$, $e_0\in W_0$, $\omega\in\gr_4$,
and rational Betti basis $(g_0,g_4)$ with $g_0=\comp(e_0)$. Then $\comp(\omega)=p\,g_0+c\,t^2g_4$ with $c\in\QQ$.
When $c=1$, which we can arrange, we call $p\in\CC/\QQ t^2=\CC/\QQ\pi^2$ the \emph{period} of the framed object
$(E,e_0,\omega)$. It is the Hodge class of $E$. If $E$ is split, then $p\equiv0$. Since $\QQ\pi^2\subset\RR$, the
number $\operatorname{Im}p$ is well defined.

\subsection{The dilogarithm and Kummer motives}
For $a\in L^\times$ let $K(a)$ be the Kummer motive, an extension of $\QQ(-1)$ by $\QQ(0)$ with class
$a\in L^\times\otimes\QQ$. It is $H^1(\Gm,\{1,a\})$ for $a\ne1$. For $z\in L\setminus\{0,1\}$ let $P(z)$ be the
dilogarithm motive, the fibre at $z$ of the dilogarithm variation \cite{BD94,HW98}, \cite[\S\S2, 7, 11]{Hai94}; the matrix below is
$\Lambda(z)$ of \cite[\S2]{Hai94} with $n=2$. It has weights $0,2,4$
with one-dimensional graded pieces. In de Rham bases $(e_0,e_1)$ of $K(a)$ and $(\omega_0,\omega_1,\omega_2)$ of
$P(z)$, adapted to the grading, there are rational Betti bases in which the comparison matrices (columns are the
Betti coordinates of $\comp$ of the de Rham basis) are
\begin{equation}\label{eq:periodmatrices}
\Pi_{K(a)}=\begin{pmatrix}1&\log a\\0&t\end{pmatrix},\qquad
\Pi_{P(z)}=\begin{pmatrix}1&-\log(1-z)&\Li_2(z)\\0&t&t\log z\\0&0&t^2\end{pmatrix}.
\end{equation}
Here $\log a$, $\log z$, $\log(1-z)$ and $\Li_2(z)$ are any determinations obtained by analytic continuation along a
common path from a point of $(0,1)$; changing the path changes the Betti basis by a rational unipotent matrix.
(Continuation around $1$ replaces row~$0$ of $\Pi_{P(z)}$ by row~$0$ minus row~$1$; continuation around $0$
replaces row~$1$ by row~$1$ plus row~$2$.) We call such a triple of determinations \emph{compatible}. For
$z\notin(-\infty,0]\cup[1,\infty)$ the principal branches are compatible.

Two subquotients of $P(z)$ are Kummer motives, as framed objects:
\begin{equation}\label{eq:Psubquot}
W_2P(z)\cong K\bigl((1-z)^{-1}\bigr),\qquad P(z)/W_0\cong K(z)\otimes\QQ(-1),
\end{equation}
with $\omega_0,\omega_1$ corresponding to $e_0,e_1$, and $\omega_1,\omega_2$ to $e_0\otimes f_1,e_1\otimes f_1$.
Indeed the Hodge realizations agree by \eqref{eq:periodmatrices}, and the Hodge realization
$\Ext^1_{\MT(L)}(\QQ(0),\QQ(1))=L^\times\otimes\QQ\to\CC/\QQ t$, $a\mapsto\log\sigma(a)$, is injective.

\subsection{The Bloch motive}\label{subsec:bloch}
Let $\beta=\sum_jn_j[z_j]$ with $n_j\in\QQ$ and $z_j\in L\setminus\{0,1\}$ satisfy the Bloch condition
\begin{equation}\label{eq:bloch}
\sum_jn_j\,z_j\wedge(1-z_j)=0\quad\text{in }\textstyle\bigwedge^2(L^\times\otimes\QQ).
\end{equation}
Put $Q(z)=P(z)\oplus\bigl(K(z)\otimes K(1-z)\bigr)$. On $M_\beta=\bigoplus_jQ(z_j)$ take the de Rham framings
\begin{gather*}
\omega=\sum_jn_j\Bigl(\omega_2^{(j)}+\tfrac12\,e_1^{(j)}\otimes e_1'^{(j)}\Bigr)\in\gr_4M_{\beta,\dR},\\
\delta=\sum_j\Bigl(\omega_0^{(j)\vee}+(e_0\otimes e_0')^{(j)\vee}\Bigr)\in(\gr_0M_{\beta,\dR})^\vee,
\end{gather*}
extended by zero on the other graded pieces. Here primes refer to the factor $K(1-z_j)$. The period of the framing
$\omega$ along the obvious Betti covector is
$\sum_jn_j\bigl(\Li_2(z_j)+\frac12\log z_j\log(1-z_j)\bigr)$, a sum of Rogers dilogarithms.

\begin{definition}\label{def:Xbeta}
$X_\beta=S/K$, where $S\subset M_\beta$ is the subobject generated by $\omega$, and $K\subset S$ is the largest
subobject with $\delta(K_\dR)=0$. We write $e(\beta)\in\Ext^1_{\MT(L)}(\QQ(-2),\QQ(0))$ for its class.
\end{definition}

\begin{proposition}\label{prop:rank2}
$X_\beta$ is either zero or an extension of $\QQ(-2)$ by $\QQ(0)$, with de Rham framings $\bar\delta$ and
$\bar\omega$. The map $\beta\mapsto e(\beta)$ is $\QQ$-linear on the space of $\beta$ satisfying \eqref{eq:bloch},
and $e(\tau\beta)=\tau^*e(\beta)$ for $\tau\in\operatorname{Aut}(L)$. If $\beta$ has all $z_j$ in a subfield $k$,
then $e(\beta)$ is the base change of a class over $k$. Finally, $X_\beta$ is a compatibly presented system.
\end{proposition}

The rank statement is proved in Appendix~\ref{app:coaction} (Corollary~\ref{cor:rank2}). The class $e(\beta)$ is
determined by the de Rham period $[M_\beta,\delta,\omega]^\dR$ (Lemma~\ref{lem:dRclass}), which is additive, so $e$
is linear. Transport of structure along $\tau$ sends $P(z)$, $K(a)$ to $P(\tau z)$, $K(\tau a)$. The objects $S,K$
are motivic, and the realizations correspond under comparison, so the last claim follows from
Section~\ref{sec:hyp}.

\begin{theorem}\label{thm:period}
Let $\beta$ satisfy \eqref{eq:bloch} and let $P_\sigma(\beta)\in\CC/\QQ\pi^2$ be the period of $X_\beta$ (zero if
$X_\beta=0$). Fix compatible determinations for each $\sigma(z_j)$.
\begin{enumerate}
\item[(i)] There are $a_j,b_j\in\QQ$ such that, with $\ell_j=\log z_j+ta_j$ and $m_j=\log(1-z_j)+tb_j$,
\begin{equation}\label{eq:flat}
\sum_jn_j\,\ell_j\wedge m_j=0\quad\text{in }\textstyle\bigwedge^2_\QQ\CC.
\end{equation}
We call such $(a_j,b_j)$ a \emph{rational flattening}. For every rational flattening,
\begin{multline}\label{eq:Pformula}
P_\sigma(\beta)\equiv\sum_jn_j\Bigl(\Li_2(z_j)+\tfrac12\log z_j\log(1-z_j)\\
+\pi i\bigl(a_j\log(1-z_j)-b_j\log z_j\bigr)\Bigr)\pmod{\QQ\pi^2}.
\end{multline}
\item[(ii)] $\operatorname{Im}P_\sigma(\beta)=\sum_jn_jD(\sigma z_j)$, where
$D(z)=\operatorname{Im}\Li_2(z)+\arg(1-z)\log|z|$ is the Bloch--Wigner function.
\item[(iii)] If $\tau\in\operatorname{Aut}(L)$ satisfies $\sigma\circ\tau=c\circ\sigma$, with $c$ complex
conjugation, then $P_\sigma(\tau\beta)\equiv\overline{P_\sigma(\beta)}\pmod{\QQ\pi^2}$.
\end{enumerate}
\end{theorem}

Parts (i) and (ii) are proved in Appendix~\ref{app:period}. Part (iii) holds because the Betti realization at
$c\circ\sigma$ is the complex conjugate of that at $\sigma$, with the de Rham structure transported by $\tau$
\cite[\S2.11]{DG05}. Since $\overline{t^2}=t^2$, the period at $c\circ\sigma$ is the conjugate period.

\begin{remark}
The flattened sum in \eqref{eq:Pformula} is Neumann's function $R(\hat\beta)=\sum_jn_jR(z_j;p_j,q_j)$ with
$p_j=2a_j$ and $q_j=-2b_j$, up to $\frac{\pi^2}6\sum_jn_j\in\QQ\pi^2$ \cite[\S2]{Neu04}. Condition \eqref{eq:flat}
is his flattening condition with rational instead of integral entries. Without the flattening term
\eqref{eq:Pformula} is false. For $\beta=[-1]$ the naive sum has imaginary part $\frac\pi2\log2\ne0=D(-1)$, and for
the Weeks manifold the naive sum has imaginary part $\vol+\frac\pi2\log|\theta|$, and real part off by
$-\frac\pi2\arg\theta\notin\QQ\pi^2$, as $\theta/\overline\theta$ is not a root of unity
(Section~\ref{sec:controls}).
\end{remark}

\subsection{Volume and Chern--Simons invariant}
Let $M$ be an oriented complete hyperbolic $3$-manifold of finite volume, with invariant trace field $k$ and
geometric embedding $k\subset\CC$. Neumann and Yang \cite[Thm.~1.2]{NY99} show that its Bloch invariant lies in
$\mathcal B(k)\otimes\QQ$. Fix a representative $\beta(M)=\sum_jn_j[z_j]$ with $z_j\in k$, satisfying
\eqref{eq:bloch} over $k$.

\begin{proposition}\label{prop:volcs}
Let $L\supset k$ be a number field. Then $\operatorname{Im}P_\sigma(\beta(M))=\vol(M)$ and
$\operatorname{Re}P_\sigma(\beta(M))\equiv-\CS(M)\pmod{\QQ\pi^2}$.
\end{proposition}

\begin{proof}
The first equality is Theorem~\ref{thm:period}(ii) together with $\vol(M)=D(\beta(M))$ \cite[Thm.~1.3]{NY99}.

For the second we use Neumann's simplicial formula. By \cite[Thm.~14.7]{Neu04} (for closed $M$, a Dehn-filling
degree one ideal triangulation of a cusped manifold; for cusped $M$, the same theorem with all cusps unfilled) there
are shapes $w_k$, lying in a number field $L'$, and integral flattenings $[w_k;p_k,q_k]$ with
$\hat\beta(M)=\sum_kn'_k[w_k;p_k,q_k]\in\widehat{\mathcal B}(\CC)$ and
$\sum_kn'_kR(w_k;p_k,q_k)\equiv i(\vol(M)+i\,\mathrm{cs}(M))\pmod{\pi^2}$, by \cite[Thm.~2.6]{Neu04}. Here
$\mathrm{cs}$ is the Chern--Simons invariant of the flat $PSL(2,\CC)$-bundle. It agrees with the Riemannian
(Meyerhoff, for cusped $M$) invariant modulo $\QQ\pi^2$ \cite[\S1]{Neu04}, which is all we use. (Neumann records
the finer statement modulo $\pi^2$ as proved up to $6$-torsion.) The image of $\hat\beta(M)$ in $\mathcal B(\CC)$ is
$\beta(M)$ \cite[\S1]{Neu04}, so $\beta'=\sum_kn'_k[w_k]$ represents $\beta(M)$. Principal branches are compatible
determinations for $w_k\notin\RR$, and for real $w_k$ Neumann's $R$ is defined by continuation on the cover
$\widehat{\CC}$, compatibly with the chosen logarithms. An integral flattening is a rational one, so
Theorem~\ref{thm:period}(i), applied over a Galois number field $L''\supset L,L'$, gives
$P_\sigma(\beta')\equiv-\CS(M)+i\vol(M)\pmod{\QQ\pi^2}$.

It remains to see that $e(\beta)=e(\beta')$ in $\Ext^1_{\MT(L'')}$. The element $\beta-\beta'$ is zero in
$\mathcal B(\CC)\otimes\QQ$ via $\sigma$. It is therefore zero via every embedding $\sigma'$ of $L''$, since
$\sigma'=\alpha\circ\sigma$ for a field automorphism $\alpha$ of $\CC$. By Theorem~\ref{thm:period}(ii) at
$\sigma'$, the imaginary part of the period of $e(\beta-\beta')$ vanishes at every embedding. The map
$\Ext^1_{\MT(L'')}(\QQ(0),\QQ(2))\to\prod_{\sigma'}\RR$ given by these imaginary parts is Borel's regulator up to a
non-zero constant (Beilinson's regulator is twice Borel's), and it is injective \cite{Bor77},
\cite[remark after Prop.~2.14]{DG05}. So $e(\beta-\beta')=0$, and by
linearity $P_\sigma(\beta)\equiv P_\sigma(\beta')$.
\end{proof}

\section{The Galois image}\label{sec:galois}

\begin{lemma}\label{lem:injective}
Assume Hypothesis~\ref{hyp:B}. For every number field $L$ the $2$-adic realization
$\Ext^1_{\MT(L)}(\QQ(0),\QQ(2))\otimes\QQ_2\to H^1(L,\QQ_2(2))$ is injective.
\end{lemma}

\begin{proof}
This is \cite[Lemma~4.1]{OAI-Zeta}; Lewko \cite[Lemma~7.3]{Lew26} gives the same argument for an arbitrary number
field. Put $A=H^1_{\rm mot}(L,\ZZ(2))$, so that the source is $A\otimes\QQ_2$ \cite[\S1.6]{DG05}.
\begin{itemize}
\item $A$ is finitely generated. It is a subquotient of $K_3(L)$ by the motivic spectral sequence, and $K_3(L)$ is
finitely generated \cite{Qui73}.
\item The coefficient sequence and the Merkurjev--Suslin theorem \cite{MS90} (weight two Beilinson--Lichtenbaum)
give injections
\[
A/2^aA\hookrightarrow H^1_{\rm mot}(L,\ZZ/2^a(2))\cong H^1(L,\ZZ/2^a(2)).
\]
\item Passing to the limit gives an injection
\[
A\otimes\ZZ_2=\varprojlim_a A/2^aA\hookrightarrow\varprojlim_aH^1(L,\ZZ/2^a(2))=H^1_{\rm cont}(L,\ZZ_2(2)),
\]
where the last equality holds because the $\varprojlim^1$ of the finite groups $H^0(L,\ZZ/2^a(2))$ vanishes
\cite{Jan88}.
\end{itemize}
By Hypothesis~\ref{hyp:B} this composite is the realization map. Tensoring with $\QQ$ proves the claim.
\end{proof}

From now on let $L$ be Galois over $\QQ$ with $\sigma:L\subset\CC$ and $c(L)=L$, and let $\tau\in\Gal(L/\QQ)$ satisfy
$\sigma\circ\tau=c\circ\sigma$. Then $\tau^2=1$. Let $\beta$ satisfy \eqref{eq:bloch}. Let $U$ be the push-out of
$X_\beta\oplus X_{\tau\beta}$ along the sum map $\QQ(0)^2\to\QQ(0)$, an extension of $\QQ(-2)^2$ by $\QQ(0)$. Choose
the de Rham basis $(e_0,\bar\omega,\bar\omega')$ and a rational Betti basis $(g_0,g_4,g_4')$. By
Theorem~\ref{thm:period}(iii) the comparison matrix is
\begin{equation}\label{eq:PiU}
\Pi_U=\begin{pmatrix}1&P&P'\\0&t^2&0\\0&0&t^2\end{pmatrix},\qquad P=P_\sigma(\beta),\quad P'=P_\sigma(\tau\beta)
=\overline P+q_0t^2,\ q_0\in\QQ.
\end{equation}

\begin{proposition}\label{prop:galois}
Assume Hypotheses~\ref{hyp:A}--\ref{hyp:C}. $U$ is a compatibly presented system. Let $G$ be the group of
Hypothesis~\ref{hyp:A} for $U$ and $G_u$ its unipotent radical, a vector group
$\left\{\left(\begin{smallmatrix}1&v_1&v_2\\0&1&0\\0&0&1\end{smallmatrix}\right)\right\}$ defined over $\QQ$. Then
$G_u(\QQ_2)$ contains a subspace $V$ with $\dim V=\dim_\QQ\operatorname{span}\{e(\beta),e(\tau\beta)\}$, and
$V\subset\{v_1=v_2\}$ only if $e(\beta)=e(\tau\beta)$. For every $s\in\CC^\times$, $G(\CC)$ contains an element
$\left(\begin{smallmatrix}1&u_1&u_2\\0&s&0\\0&0&s\end{smallmatrix}\right)$. Finally $\dim G\ge1+\dim V$.
\end{proposition}

\begin{proof}
$U$ is a subquotient of $X_\beta\oplus X_{\tau\beta}$, and hence compatibly presented by
Proposition~\ref{prop:rank2}. In the basis $(g_0,g_4,g_4')$, an element $\gamma\in\Gal(\overline L/L)$ acts on
$U_\B\otimes\QQ_2$ by $\left(\begin{smallmatrix}1&c_\beta(\gamma)&c_{\tau\beta}(\gamma)\\0&\chi(\gamma)^{-2}&0\\
0&0&\chi(\gamma)^{-2}\end{smallmatrix}\right)$, where $\chi$ is the $2$-adic cyclotomic character and $c_x$ is a
cocycle representing the realized class of $e(x)$ in $H^1(L,\QQ_2(2))$.

All these matrices lie in the algebraic group of matrices
$\left(\begin{smallmatrix}1&*&*\\0&s&0\\0&0&s\end{smallmatrix}\right)$, whose unipotent elements are those with
$s=1$. So $G_u=G\cap\{s=1\}$ is a vector group, defined over $\QQ$ because $G$ is. Let
$N=\Gal(\overline L/L(\mu_{2^\infty}))$. On $N$ the image is the group $\{(c_\beta(\gamma),c_{\tau\beta}(\gamma))\}$.
Its Zariski closure is its $\QQ_2$-span $V$, which is connected, so $V\subset G_u(\QQ_2)$. Since $\chi^{-2}$ has
infinite image, the projection of $G$ to the diagonal torus is onto $\Gm$. This gives the elements with arbitrary
$s$, and $\dim G\ge1+\dim V$.

Now $(a,b)\perp V$ iff the cocycle $a\,c_\beta+b\,c_{\tau\beta}$ vanishes on $N$. By inflation--restriction this
holds iff its class lies in $H^1(\Gal(L(\mu_{2^\infty})/L),\QQ_2(2))$. That group is zero: up to a finite group the
Galois group is pro-cyclic and acts through the non-trivial character $\chi^2$. So $(a,b)\perp V$ iff
$a\,e(\beta)+b\,e(\tau\beta)=0$ in $H^1(L,\QQ_2(2))$, iff the same relation holds in $\Ext^1\otimes\QQ_2$
(Lemma~\ref{lem:injective}). Hence $\dim V$ is the rank of $\{e(\beta),e(\tau\beta)\}$. In particular
$V\subset\{v_1=v_2\}$, i.e.\ $(1,-1)\perp V$, iff $e(\beta)=e(\tau\beta)$.
\end{proof}

\section{Proofs of the theorems}\label{sec:proofs}

\subsection{The orbit}
Let $g=\left(\begin{smallmatrix}1&u_1&u_2\\0&s&0\\0&0&s\end{smallmatrix}\right)\in G(\CC)$ and
$v=\left(\begin{smallmatrix}1&v_1&v_2\\0&1&0\\0&0&1\end{smallmatrix}\right)\in G_u(\CC)$. Then
\begin{equation}\label{eq:orbit}
g\,v\,\Pi_U=\begin{pmatrix}1&P+(v_1+u_1)t^2&P'+(v_2+u_2)t^2\\0&st^2&0\\0&0&st^2\end{pmatrix}.
\end{equation}

\begin{proof}[Proof of Theorem~C]
Let $L$ be the Galois closure of $k=k(M)$, which is stable under $c$. Take $\beta=\beta(M)$ as above, and
$P,P',q_0$ as in \eqref{eq:PiU}. By Proposition~\ref{prop:volcs}, $\vol(M)=\operatorname{Im}P=(P-P'+q_0t^2)/2i$.

Suppose $F(\pi,\vol(M))=0$ with $F\in\Qbar[X,Y]$ non-zero. Then $F_2(X^2,Y):=F(X,Y)F(-X,Y)$ is a non-zero polynomial
in $X^2$ and $Y$ with $F_2(\pi^2,\vol(M))=0$. Since $\pi^2=-t^2/4$, the polynomial
\[
R(\Pi)=F_2\bigl(-\Pi_{22}/4,\ (\Pi_{12}-\Pi_{13}+q_0\Pi_{22})/2i\bigr)
\]
in the entries of the comparison matrix vanishes at $\Pi_U$. (Rows and columns are indexed $1,2,3$.) By
Hypothesis~\ref{hyp:A}, $R$ vanishes on $G(\CC)\Pi_U$.

If $G_u\subset\{v_1=v_2\}$, then $V\subset\{v_1=v_2\}$, so $e(\beta)=e(\tau\beta)$
(Proposition~\ref{prop:galois}), so $P\equiv P'\equiv\overline P$ modulo $\QQ\pi^2$ and
$\vol(M)=\operatorname{Im}P=0$. That is impossible, so some $v\in G_u(\CC)$ has $v_1\ne v_2$. By
\eqref{eq:orbit}, as $s$ ranges over $\CC^\times$ and $v$ over the line $\CC v\subset G_u(\CC)$, the pair
$(\Pi_{22},\Pi_{12}-\Pi_{13})$ on the orbit ranges over all of $\CC^\times\times\CC$. Hence
$F_2(-y/4,(w+q_0y)/2i)=0$ for all $(y,w)\in\CC^\times\times\CC$, so $F_2=0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~A]
Keep the notation, and put $k_0=k\cap\overline k$. The alternatives exclude each other, since (b) says in particular
that $\CS(M)/\pi^2$ is transcendental.
\begin{itemize}
\item $e(\beta)\ne0$, since $\operatorname{Im}P=\vol(M)\ne0$.
\item Suppose $e(\beta)$ and $e(\tau\beta)$ are linearly dependent, say $e(\tau\beta)=\lambda e(\beta)$. Applying
$\tau^*$ and using $\tau^2=1$ gives $\lambda^2=1$, and $\lambda=1$ is excluded as in the proof of Theorem~C. So
$\tau^*e(\beta)=e(\tau\beta)=-e(\beta)=e(-\beta)$.
\item In that case alternative~(a) holds. The period of $X_{\beta'}$ modulo $\QQ\pi^2$ depends only on, and linearly
on, the class $e(\beta')$ (as in the proof of Proposition~\ref{prop:volcs}), so $P_\sigma(\tau\beta)\equiv-P_\sigma(\beta)$.
By Theorem~\ref{thm:period}(iii), $P_\sigma(\tau\beta)\equiv\overline{P_\sigma(\beta)}$. Hence
$2\operatorname{Re}P_\sigma(\beta)\in\QQ\pi^2$, and $\CS(M)\in\QQ\pi^2$ by Proposition~\ref{prop:volcs}. This step
uses none of the hypotheses.
\item Now suppose $k_0\subset\RR$; we show that the dependent case cannot occur. Every $\gamma\in\Gal(L/k)$ fixes each $z_j$, so $\gamma\beta=\beta$ and, by the transport clause of
Proposition~\ref{prop:rank2}, $\gamma^*e(\beta)=e(\gamma\beta)=e(\beta)$. Hence $e(\beta)$ is fixed by $\Gal(L/k)$,
and also by
$\tau\Gal(L/k)\tau^{-1}=\Gal(L/\tau k)$. So it is fixed by the group these generate, which is $\Gal(L/k\cap\tau k)$.
Under $\sigma$ the field $k\cap\tau k$ is $k_0$.
\item Since $\sigma(k_0)\subset\RR$, for $x\in k\cap\tau k$ we have $\sigma(\tau x)=\overline{\sigma(x)}=\sigma(x)$, so
$\tau$ fixes $k\cap\tau k$ and $\tau\in\Gal(L/k\cap\tau k)$. Then $e(\beta)=\tau^*e(\beta)=-e(\beta)$, so
$e(\beta)=0$, a contradiction.
\end{itemize}
It remains to show that alternative~(b) holds when $e(\beta)$ and $e(\tau\beta)$ are independent. By
Proposition~\ref{prop:galois}, $\dim V=2$, so $G_u$ is the full vector group. By \eqref{eq:orbit} the triple
$(\Pi_{22},\Pi_{12},\Pi_{13})$ then ranges over $\CC^\times\times\CC\times\CC$ on the orbit. As in the proof of
Theorem~C this shows that $\pi$, $P$ and $P'$, hence $\pi$, $\operatorname{Im}P=(P-P'+q_0t^2)/2i$ and
$\operatorname{Re}P=(P+P'-q_0t^2)/2$, are algebraically independent. By Proposition~\ref{prop:volcs}, any real
representative of $\CS(M)$ is $-\operatorname{Re}P+r\pi^2$ with $r\in\QQ$, which gives the theorem.

If $[k:\QQ]$ is odd, then $k_0$ has odd degree and is stable under conjugation. Conjugation is an automorphism of
$k_0$ of order at most two, and order two would force even degree. So $k_0\subset\RR$.
\end{proof}

\begin{theorem}\label{thm:several}
Assume Hypotheses~\ref{hyp:A}--\ref{hyp:C}. Let $M_1,\dots,M_n$ be oriented complete hyperbolic $3$-manifolds of
finite volume. Let $L$ be a Galois number field, stable under conjugation, containing their invariant trace fields,
and $\tau$ as above. Then
\begin{multline*}
\trdeg_\QQ\QQ\bigl(\pi,\vol(M_i),\CS(M_i):1\le i\le n\bigr)\\
\ge\ 1+\dim_\QQ\operatorname{span}\{e(\beta(M_i)),e(\tau\beta(M_i))\}_{i}.
\end{multline*}
\end{theorem}

\begin{proof}
Apply Hypothesis~\ref{hyp:A} to the push-out of $\bigoplus_i(X_{\beta(M_i)}\oplus X_{\tau\beta(M_i)})$ along
$\QQ(0)^{2n}\to\QQ(0)$. Its comparison matrix has first row $(1,P_1,P'_1,\dots,P_n,P'_n)$ and diagonal $t^2$. The
computation of Proposition~\ref{prop:galois}, with the cocycles of all $2n$ classes, gives $\dim G\ge1+\dim V$,
with $\dim V$ the rank on the right. The field
generated by the entries is $\Qbar(\pi^2,P_i,P_i')$, and it lies in
$\Qbar(\pi,\vol(M_i),\CS(M_i))$ by Proposition~\ref{prop:volcs}.
\end{proof}

\section{Examples and controls}\label{sec:controls}

Each check below is a case where the conclusion is known to be false, or a numerical identity is known. The argument
must stop at a named step in each.

\begin{enumerate}
\item \emph{Amphicheiral manifolds.} Reversing the orientation replaces $\beta$ by $-\overline\beta$
\cite[\S9]{NY99}. So an amphicheiral $M$ has $k=\overline k$, $\tau^*e(\beta)=-e(\beta)$, and $V$ is the
antidiagonal $\{v_2=-v_1\}$. For the figure-eight knot complement, $k=\QQ(\sqrt{-3})$ and $\beta=2[e^{i\pi/3}]$.
Theorem~C applies and gives the second half of Corollary~D. On the orbit \eqref{eq:orbit}, $P+P'$ changes only
through $u_1+u_2$; on the antidiagonal $v_1+v_2=0$. This is consistent with the true relation
$\operatorname{Re}P\in\QQ\pi^2$, since $\CS=0$. In the proof of Theorem~A the dependent case occurs, with
$\lambda=-1$, and the third bullet gives alternative~(a), correctly. The descent bullet does not apply:
$k_0=k=\QQ(\sqrt{-3})\not\subset\RR$ and $\tau$ induces the non-trivial automorphism of $k$, so
$\tau\notin\Gal(L/k\cap\tau k)=\Gal(L/k)$.
\item \emph{Classes fixed by $\tau$} (for example $\beta+\tau\beta$). Here $V\subset\{v_1=v_2\}$ and the imaginary
part is $0$. The argument stops at ``$V\not\subset\{v_1=v_2\}$'' in the proof of Theorem~C. It does not stop
earlier, at ``class non-zero'': the class can be non-zero.
\item \emph{Rational points} ($\beta=[-1]$ or $[1/2]$). Here $\Ext^1_{\MT(\QQ)}(\QQ(0),\QQ(2))=0$, so $e(\beta)=0$,
$V=0$, and the argument stops at the same step. The period is in $\QQ\pi^2$: the flattened formula
\eqref{eq:Pformula} gives $-\pi^2/12$ and $\pi^2/12$. The naive Rogers sum for $[-1]$ has imaginary part
$\frac\pi2\log2$.
\item \emph{Formal sums outside the Bloch group.} If \eqref{eq:bloch} fails, Proposition~\ref{prop:flat} gives no
Betti framing of the shape of Appendix~\ref{app:period} that kills the weight-two coaction, and the argument of
Appendix~\ref{app:coaction} does not apply. Nothing about $D(z)$ alone follows.
\item \emph{The Weeks manifold.} $k=\QQ(\theta)$ with $\theta^3-\theta+1=0$ of discriminant $-23$,
$\beta(W)=[\theta]$ in $\mathcal B(k)\otimes\QQ$, established numerically in \cite[Ex.~9.3]{NY99} (Theorem~A
for $W$ needs only $[k:\QQ]=3$), and $\vol=D(\theta)=0.9427\ldots$. Here $k_0=\QQ$, so alternative~(b) of
Theorem~A holds. If
the Weeks manifold were amphicheiral, $e(\beta)$ would descend to $\QQ$ and vanish, so the theorem correctly
predicts that it is chiral. Numerically (60 digits):
\begin{itemize}
\item $\log(1-\theta)=3\log\theta-\pi i$, so the rational flattenings are $b=3a+\frac12$;
\item for each of $a=0,\frac12,-1,\frac13,\frac57$, \eqref{eq:Pformula} gives $\operatorname{Im}P=\vol$ to
$10^{-61}$, and $-\operatorname{Re}P/2\pi^2$ differs from Neumann--Yang's value
$\CS/2\pi^2\equiv0.0600430666787\ldots$ by $-\frac16,-\frac5{12},\frac13,-\frac13,-\frac{11}{21}$ respectively;
\item without the flattening term, the difference is $-\frac16+\frac{\arg\theta}{4\pi}=-0.11065544887\ldots$,
which is irrational since $\theta/\overline\theta$ is not a root of unity.
\end{itemize}
The value $0.0600430666787\ldots$ comes from the $\eta$-invariant \cite[\S9]{NY99}, not from our computation, so the
check is not circular.
\end{enumerate}

\begin{remark}
The same method gives other consequences of the hypotheses that are classically open. Take $L=\QQ(\zeta_8)$,
where $K_3^{\rm ind}$ has rank two and $\tau$ acts by $-1$. The classes $e([i])$ and $e([\zeta_8]+[\zeta_8^3])$ are
independent, by Borel's regulator at the two complex places. Then Theorem~\ref{thm:several}, applied to the
corresponding motives, shows that $\pi$, $G=D(i)$ and $\sqrt2L(2,\chi_{-8})=D(\zeta_8)+D(\zeta_8^3)$ are
algebraically independent. These are claims of the kind the December release makes, and they inherit its status.
\end{remark}

\appendix

\section{Motivic periods and the coaction lemma}\label{app:coaction}

We use Brown's formalism \cite[\S2]{Bro17} for the Tannakian category $\MT(L)$ with fibre functors $\omega_\dR$ and
$\omega_\B$. Let $\mathcal P=\operatorname{Isom}^\otimes(\omega_\dR,\omega_\B)$, a right torsor under $G^\dR$, with
comparison point $\comp\in\mathcal P(\CC)$. For an object $M$, $\lambda\in M_\B^\vee$ and $\omega\in M_\dR$, the
\emph{motivic period} $[M,\lambda,\omega]^{\mathfrak m}$ is the function $\phi\mapsto\lambda(\phi(\omega))$ on
$\mathcal P$. Its period is $\per[M,\lambda,\omega]^{\mathfrak m}=\lambda(\comp\,\omega)$. For $f\in M_\dR^\vee$,
the \emph{de Rham period} $[M,f,\omega]^\dR$ is the function $g\mapsto f(g\omega)$ on $G^\dR$. These functions form
rings $\mathcal P^{\mathfrak m}$ and $\mathcal P^\dR$. The right action of $G^\dR$ on $\mathcal P$ gives the
coaction $\Delta:\mathcal P^{\mathfrak m}\to\mathcal P^{\mathfrak m}\otimes\mathcal P^\dR$,
\begin{equation}\label{eq:coaction}
\Delta[M,\lambda,\omega]^{\mathfrak m}=\sum_i[M,\lambda,e_i]^{\mathfrak m}\otimes[M,e_i^\vee,\omega]^\dR,
\end{equation}
for any basis $(e_i)$ of $M_\dR$. (Evaluate both sides at $(\phi,g)$; this is $\lambda(\phi(g\omega))$.) The torus
$\Gm\subset G^\dR$ acts on $\mathcal P^\dR$ by conjugation, and this action grades it. If $e_i\in\gr_{2a}$ and $\omega\in\gr_{2b}$, then
$[M,e_i^\vee,\omega]^\dR$ is homogeneous of weight $2(b-a)$.

\begin{lemma}\label{lem:zero}
\begin{enumerate}
\item[(a)] $[M,\lambda,\omega]^{\mathfrak m}=0$ iff $\lambda$ vanishes on $\langle\omega\rangle_\B$.
\item[(b)] $[M,f,\omega]^\dR=0$ iff $f$ vanishes on $\langle\omega\rangle_\dR$.
\end{enumerate}
Here $\langle\omega\rangle\subset M$ is the subobject generated by $\omega$.
\end{lemma}

\begin{proof}
$\langle\omega\rangle_\dR$ is the span of $G^\dR\omega$, and for any $\phi\in\mathcal P(R)$ the image
$\phi(\langle\omega\rangle_\dR)$ is $\langle\omega\rangle_\B\otimes R$.
\end{proof}

Given $(M,\lambda,\omega)$, let $S=\langle\omega\rangle$ and let $K_\lambda\subset S$ be the largest subobject with
$\lambda(K_{\lambda,\B})=0$; it is the sum of all such subobjects. The quotient $Y=S/K_\lambda$, with the induced
$\bar\lambda,\bar\omega$, has the same motivic period. It is generated by $\bar\omega$, and it is
\emph{$\bar\lambda$-cogenerated}: no non-zero subobject of $Y$ is killed by $\bar\lambda$. The same construction
with a de Rham covector $f$ gives the minimal object $S/K_f$, which has the same de Rham period. The object $X_\beta$
of Definition~\ref{def:Xbeta} is of this kind, for $f=\delta$.

\begin{lemma}[Coaction lemma]\label{lem:coaction}
Let $Y$ have weights in $\{0,2,4\}$, let $\omega\in\gr_4Y_\dR$, and suppose $Y$ is generated by $\omega$ and
$\lambda$-cogenerated. Put
\[
\Delta_{(2)}[Y,\lambda,\omega]^{\mathfrak m}=\sum_i[Y,\lambda,b_i]^{\mathfrak m}\otimes[Y,b_i^\vee,\omega]^\dR,
\]
the weight-two part of \eqref{eq:coaction}, where $(b_i)$ is a basis of $\gr_2Y_\dR$. If this element vanishes,
then $\gr_2Y=0$. Moreover $\dim\gr_0Y\le1$ and $\dim\gr_4Y\le1$.
\end{lemma}

\begin{proof}
First, $\{[Y,\lambda,b_i]^{\mathfrak m}\}_i$ is linearly independent. A relation is $[Y,\lambda,b]^{\mathfrak m}=0$
with $b=\sum c_ib_i$. By Lemma~\ref{lem:zero}(a), $\lambda$ then kills $\langle b\rangle_\B$, so $\langle b\rangle=0$
by cogeneration, and $b=0$.

Second, $\{[Y,b_i^\vee,\omega]^\dR\}_i$ is linearly independent. A relation means that $f=\sum d_ib_i^\vee$
(extended by zero via the grading) kills $\langle\omega\rangle_\dR=Y_\dR$, by Lemma~\ref{lem:zero}(b), so $f=0$.

A sum $\sum_ix_i\otimes y_i$ of a nonempty family with both sides independent is non-zero. So
$\Delta_{(2)}=0$ forces $\gr_2Y=0$.

For the last claims: $U$ acts trivially on graded pieces, so $\gr_4Y_\dR=\QQ\omega$. Also $W_0Y\cong\QQ(0)^r$, every
line of $W_0Y$ is a subobject, and cogeneration makes $\lambda|_{W_0Y_\B}$ injective, so $r\le1$.
\end{proof}

\begin{lemma}\label{lem:dRclass}
Let $E$ be an extension of $\QQ(-2)$ by $\QQ(0)$ with de Rham framings $\delta$ on $\gr_0$ and $\omega$ in $\gr_4$
(both non-zero). Its class is determined by $[E,\delta,\omega]^\dR$, and $[E,\delta,\omega]^\dR=0$ iff $E$ is
split. For a direct sum, de Rham periods add.
\end{lemma}

\begin{proof}
Restricted to $U$, $g\mapsto\delta(g\omega)$ is a $\Gm$-equivariant homomorphism $U\to\Ga(2)$. Under
$\Ext^1=\Hom_{\Gm}(U^{\rm ab},\Ga(2))$ \cite[\S2.1]{DG05} it is the class of $E$.
\end{proof}

\begin{corollary}\label{cor:rank2}
Let $\beta$ satisfy \eqref{eq:bloch}. Let $\Lambda$ be a Betti covector on $M_\beta$ that equals $\delta$ on
$W_0M_\beta$ and satisfies $\Delta_{(2)}[M_\beta,\Lambda,\omega]^{\mathfrak m}=0$. (Such $\Lambda$ exist:
Proposition~\ref{prop:flat}.) Let $Y=S/K_\Lambda$. Then:
\begin{itemize}
\item $X_\beta$ is a quotient of $Y$;
\item both are zero or extensions of $\QQ(-2)$ by $\QQ(0)$, with the same class;
\item the period of $X_\beta$ is $\Lambda(\comp\,\omega)$ modulo $\QQ\pi^2$.
\end{itemize}
\end{corollary}

\begin{proof}
On $W_0M_\beta=\bigoplus\QQ(0)$ the comparison is the identity, so $\Lambda$ and $\delta$ have the same kernel
there. The grading is functorial, so $W_0K_{\Lambda,\dR}$ is the weight-zero part of $K_{\Lambda,\dR}$, and
$\delta(K_{\Lambda,\dR})=\delta(W_0K_\Lambda)=\Lambda(W_0K_\Lambda)=0$. Hence $K_\Lambda\subset K$, and
$X_\beta=S/K$ is a quotient of $Y$.

Since $[Y,\bar\Lambda,\bar\omega]^{\mathfrak m}=[M_\beta,\Lambda,\omega]^{\mathfrak m}$ as functions on
$\mathcal P$, and $\Delta_{(2)}$ is the component of $\Delta$ in $\mathcal P^{\mathfrak m}\otimes\mathcal
P^\dR_{2}$, we have $\Delta_{(2)}[Y,\bar\Lambda,\bar\omega]^{\mathfrak m}=0$. By Lemma~\ref{lem:coaction}, $Y$ has
$\gr_2=0$ and graded pieces of dimension at most one in weights $0,4$. So the
same holds for $X_\beta$. The covector $\delta$ descends to $Y$, and
$[Y,\bar\delta,\bar\omega]^\dR=[M_\beta,\delta,\omega]^\dR=[X_\beta,\bar\delta,\bar\omega]^\dR$. By
Lemma~\ref{lem:dRclass}, $Y$ and $X_\beta$ have the same class. A rank-one $X_\beta$ is impossible: generation by
$\bar\omega$ and $\delta$-cogeneration exclude it.

Finally, $\bar\Lambda\in Y_\B^\vee$ equals $1$ on the Betti generator of $W_0Y$. So the period of $Y$, which is that
of $X_\beta$, is $\bar\Lambda(\comp\bar\omega)=\Lambda(\comp\,\omega)$ modulo $\QQ t^2$. If $X_\beta=0$, then
$Y\in\{0,\QQ(-2)\}$ and $\Lambda(\comp\,\omega)\in\QQ t^2$, because $\Lambda$ is rational.
\end{proof}

\section{The \texorpdfstring{$(1,1)$}{(1,1)} coaction of the Rogers framing, and the period}\label{app:period}

\subsection{Kummer periods}
For $a\in L^\times$ with Betti basis as in \eqref{eq:periodmatrices}, put
$\log^{\mathfrak m}a=[K(a),g_0^\vee,e_1]^{\mathfrak m}$, $t^{\mathfrak m}=[K(a),g_1^\vee,e_1]^{\mathfrak m}$ (the
latter is the motivic period of $\QQ(-1)$), and $a^\dR=[K(a),e_0^\vee,e_1]^\dR$. Write
$\mathbb L^\dR=[K(a),e_1^\vee,e_1]^\dR=[\QQ(-1),f_1^\vee,f_1]^\dR$, a unit of $\mathcal P^\dR$. Let $V^{\mathfrak m}$ be the
$\QQ$-span of all $[E,\lambda,e]^{\mathfrak m}$ with $E$ an extension of $\QQ(-1)$ by $\QQ(0)$ and $e\in\gr_2E_\dR$.

\begin{lemma}\label{lem:kummer}
\begin{enumerate}
\item[(a)] $a\mapsto a^\dR$ is an injective $\QQ$-linear map $L^\times\otimes\QQ\to\mathcal P^\dR$.
\item[(b)] $V^{\mathfrak m}=\{\log^{\mathfrak m}A+c\,t^{\mathfrak m}\}$, with $\log^{\mathfrak m}$ extended
$\QQ$-linearly to $L^\times\otimes\QQ$ up to $\QQ t^{\mathfrak m}$.
\item[(c)] The period map is injective on $V^{\mathfrak m}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Linearity follows from Baer sums and the argument of Lemma~\ref{lem:dRclass} for extensions of
$\QQ(-1)$ by $\QQ(0)$. If $a^\dR=0$, then $e_0^\vee$ kills
$\langle e_1\rangle$, so $K(a)$ splits and $a=0$.

(b) Every such $E$ is some $K(a)$, and $[K(a),\lambda,e_1]^{\mathfrak m}$ is linear in $\lambda$.
Baer sums give $\log^{\mathfrak m}(ab)=\log^{\mathfrak m}a+\log^{\mathfrak m}b+r\,t^{\mathfrak m}$ with $r\in\QQ$.

(c) Suppose $\log\sigma(A)+c't=0$ with $A\in L^\times$ after clearing denominators. Then $\sigma(A)$ is a root of
unity, so $A$ is torsion and $K(A)$ splits. The element is then $c''t^{\mathfrak m}$ with period $c''t=0$.
\end{proof}

\subsection{The \texorpdfstring{$(1,1)$}{(1,1)} coaction}
Fix compatible determinations for each $z_j$, and rationals $a_j,b_j$. Put $\ell_j=\log z_j+ta_j$ and
$m_j=\log(1-z_j)+tb_j$. Define the Betti covector $\Lambda$ on $M_\beta$ as follows:
\begin{itemize}
\item on $P(z_j)$: $\Lambda(g_0)=1$, $\Lambda(g_1)=-b_j$, $\Lambda(g_2)=0$;
\item on $K(z_j)\otimes K(1-z_j)$: $\Lambda=(g_0^\vee+a_jg_1^\vee)\otimes(g_0'^\vee+b_jg_1'^\vee)$.
\end{itemize}
Then $\Lambda=\delta$ on $W_0$. By \eqref{eq:periodmatrices},
\begin{gather*}
\Lambda(\comp\,\omega_1^{(j)})=-m_j,\qquad\Lambda(\comp\,\omega_2^{(j)})=\Li_2(z_j)-b_jt\log z_j,\\
\Lambda(\comp\,(e_1\otimes e_0')^{(j)})=\ell_j,\qquad\Lambda(\comp\,(e_0\otimes e_1')^{(j)})=m_j,\\
\Lambda(\comp\,(e_1\otimes e_1')^{(j)})=\ell_jm_j.
\end{gather*}

\begin{proposition}\label{prop:flat}
$\Delta_{(2)}[M_\beta,\Lambda,\omega]^{\mathfrak m}=\frac12\sum_jn_j\bigl(\ell_j^{\mathfrak m}\otimes\mathbb L^\dR(1-z_j)^\dR
-m_j^{\mathfrak m}\otimes\mathbb L^\dR z_j^\dR\bigr)$, where $x^{\mathfrak m}\in V^{\mathfrak m}$ denotes the unique element with
period $x$. This vanishes iff $(a_j,b_j)$ is a rational flattening \eqref{eq:flat}. Rational flattenings exist if
and only if $\beta$ satisfies \eqref{eq:bloch}.
\end{proposition}

\begin{proof}
\emph{The coaction.} The basis of $\gr_2$ of $Q(z_j)$ is $\omega_1$, $e_1\otimes e_0'$, $e_0\otimes e_1'$. We compute
each term of $\Delta_{(2)}$.
\begin{itemize}
\item On $P(z_j)$: $[P,\omega_1^\vee,\omega_2]^\dR=\mathbb L^\dR z_j^\dR$ by the second isomorphism of \eqref{eq:Psubquot}, and
$[P,\Lambda,\omega_1]^{\mathfrak m}=(-m_j)^{\mathfrak m}$ by Lemma~\ref{lem:kummer}(c).
\item On $K(z_j)\otimes K(1-z_j)$: the minimal object for $((e_1\otimes e_0')^\vee,e_1\otimes e_1')$ is the
quotient by $\QQ(0)\otimes K(1-z_j)$, which is $\QQ(-1)\otimes K(1-z_j)$. So that de Rham period is
$\mathbb L^\dR(1-z_j)^\dR$, since $[K(a)\otimes\QQ(-1),(e_0\otimes f_1)^\vee,e_1\otimes f_1]^\dR=a^\dR\,\mathbb L^\dR$;
symmetrically $[\,\cdot\,,(e_0\otimes e_1')^\vee,e_1\otimes e_1']^\dR=\mathbb L^\dR z_j^\dR$.
\end{itemize}
Summing with the weights $n_j$ and $\frac12$,
\[
\Delta_{(2)}=\sum_jn_j\Bigl((-m_j)^{\mathfrak m}\otimes\mathbb L^\dR z_j^\dR+\tfrac12\ell_j^{\mathfrak m}\otimes\mathbb L^\dR(1-z_j)^\dR
+\tfrac12m_j^{\mathfrak m}\otimes\mathbb L^\dR z_j^\dR\Bigr),
\]
which is the stated formula.

\emph{The flattening criterion.} Multiplication by the unit $\mathbb L^\dR$ is injective, so we may drop it.
Let $V_A\subset\CC$ be the $\QQ$-span of $t$ and the $\log\sigma(x)$,
$x\in L^\times$. By Lemma~\ref{lem:kummer}, $\Delta_{(2)}=0$ iff
$\sum_jn_j(\ell_j\otimes\bar m_j-m_j\otimes\bar\ell_j)=0$ in $V_A\otimes(V_A/\QQ t)$, where bars denote reduction
modulo $\QQ t$. This uses the identification $L^\times\otimes\QQ\cong V_A/\QQ t$, $x\mapsto\log\sigma(x)$, and
$\bar\ell_j\leftrightarrow z_j$, $\bar m_j\leftrightarrow1-z_j$. The map
$\bigwedge^2V_A\to V_A\otimes(V_A/\QQ t)$, $x\wedge y\mapsto x\otimes\bar y-y\otimes\bar x$, is injective. To see
this, write $V_A=\QQ t\oplus W$: then $t\wedge w\mapsto t\otimes\bar w$, and $\bigwedge^2W\hookrightarrow W\otimes W$.
So $\Delta_{(2)}=0$ iff $\sum_jn_j\ell_j\wedge m_j=0$ in $\bigwedge^2V_A\subset\bigwedge^2_\QQ\CC$.

\emph{Existence.} Reducing modulo $\QQ t$, condition \eqref{eq:flat} implies \eqref{eq:bloch}. Conversely, if
\eqref{eq:bloch} holds (we may assume all $n_j\neq0$), then $\sum_jn_j\log z_j\wedge\log(1-z_j)$ lies in
$\bigwedge^2V'$ for $V'=\operatorname{span}_\QQ(t,\log z_j,\log(1-z_j))$, and in the kernel of
$\bigwedge^2V'\to\bigwedge^2(V'/\QQ t)\hookrightarrow\bigwedge^2(V_A/\QQ t)$, which is $t\wedge V'$. Write it as $t\wedge\sum_j(r_j\log z_j+s_j\log(1-z_j))$
with $r_j,s_j\in\QQ$. Since $\ell_j\wedge m_j=\log z_j\wedge\log(1-z_j)+t\wedge(a_j\log(1-z_j)-b_j\log z_j)$, the
choice $a_j=-s_j/n_j$, $b_j=r_j/n_j$ gives \eqref{eq:flat}.
\end{proof}

\begin{remark}[Control]
The sign of the product term matters. For the framing $\omega_2^{(j)}-\frac12e_1\otimes e_1'$ (period
$\Li_2-\frac12\log z\log(1-z)$) the same computation gives
$\Delta_{(2)}=-\frac12\sum_jn_j\bigl(3m_j^{\mathfrak m}\otimes\mathbb L^\dR z_j^\dR+\ell_j^{\mathfrak m}\otimes\mathbb L^\dR(1-z_j)^\dR\bigr)$,
and for the plain framing $\omega_2^{(j)}$ it gives $-\sum_jn_jm_j^{\mathfrak m}\otimes\mathbb L^\dR z_j^\dR$. Neither is
antisymmetric, so \eqref{eq:bloch} does not kill it. For $\beta=[\theta]$ (Weeks) both are non-zero for every
rational flattening; numerically the corresponding sums depend on the flattening modulo $\QQ\pi^2$ and have
imaginary part $\ne D(\theta)$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:period}]
(i) Let $(a_j,b_j)$ be a rational flattening. By Proposition~\ref{prop:flat} and Corollary~\ref{cor:rank2}, the
period of $X_\beta$ is
\[
\Lambda(\comp\,\omega)=\sum_jn_j\Bigl(\Li_2(z_j)-b_jt\log z_j+\tfrac12\ell_jm_j\Bigr).
\]
Expanding $\frac12\ell_jm_j=\frac12\log z_j\log(1-z_j)+\pi i(a_j\log(1-z_j)+b_j\log z_j)+\frac12a_jb_jt^2$ gives
\eqref{eq:Pformula}. This also proves Proposition~\ref{prop:rank2}, and shows that the right side of
\eqref{eq:Pformula} does not depend on the flattening modulo $\QQ\pi^2$.

(ii) Write $\ell_j=x_1+iy_1$ and $m_j=x_2+iy_2$, so $x_1=\log|z_j|$, $y_1=\arg z_j+2\pi a_j$, $x_2=\log|1-z_j|$
and $y_2=\arg(1-z_j)+2\pi b_j$, with the chosen determinations. The imaginary part of the $j$-th term of
\eqref{eq:Pformula}, minus $D(z_j)$, is
\begin{multline*}
\tfrac12\bigl(\arg z_j\log|1-z_j|-\arg(1-z_j)\log|z_j|\bigr)+\pi\bigl(a_j\log|1-z_j|-b_j\log|z_j|\bigr)\\
=\tfrac12\bigl(y_1x_2-x_1y_2\bigr).
\end{multline*}
Here we used $D(z)=\operatorname{Im}\Li_2(z)+\arg(1-z)\log|z|$, valid for compatible determinations because both
sides change in the same way under continuation. The map $(u,v)\mapsto\operatorname{Re}u\operatorname{Im}v-
\operatorname{Im}u\operatorname{Re}v$ is $\QQ$-bilinear and alternating, so it factors through $\bigwedge^2_\QQ\CC$.
By \eqref{eq:flat}, $\sum_jn_j(x_1y_2-y_1x_2)=0$. Hence $\operatorname{Im}P_\sigma(\beta)=\sum_jn_jD(\sigma z_j)$.
\end{proof}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used
to search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The
author directed the project and is responsible for its content. The hypotheses on which the results depend come
from preprints that OpenAI describes as AI-generated.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}